\documentclass[11pt]{article}
\newcommand{\shorttitle}{Tensor-train ranks of Gram fibers}
\usepackage[T1]{fontenc}
\usepackage{mathpazo,tgheros,lmodern}
\usepackage{tgpagella}
\usepackage{amsmath,amssymb}
\usepackage[letterpaper,left=1.08in,right=1.08in,top=0.92in,bottom=0.92in,headheight=15pt]{geometry}
\usepackage[american]{babel}
\usepackage{microtype,mathtools,amsthm,booktabs,array,longtable,tabularx}
\usepackage{graphicx,xcolor,tikz,pgfplots,caption,float,enumitem,fancyhdr,csquotes,multicol}
\usetikzlibrary{arrows.meta,positioning,calc,patterns}
\pgfplotsset{compat=1.18}
\definecolor{ink}{HTML}{263B49}
\definecolor{accent}{HTML}{215D64}
\definecolor{muted}{HTML}{64727C}
\definecolor{warm}{HTML}{A56539}
\usepackage[style=apa,backend=biber,sortcites=true,doi=true,url=true,maxcitenames=2]{biblatex}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{colorlinks=true,linktoc=all,bookmarksopen=true,linkcolor=ink,citecolor=accent,urlcolor=accent,pdfauthor={Justin Candler, Nous Enterprises LLC}}
\usepackage{url}
\setlist{nosep,leftmargin=2em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}

\newcommand{\manuscriptfront}[2]{%
  \thispagestyle{empty}
  \begingroup\setlength{\parindent}{0pt}
  {\sffamily\footnotesize\color{muted}NOUS ENTERPRISES LLC\hfill MATHEMATICAL RESEARCH PREPRINT\par}
  \vspace{1mm}\noindent{\color{ink}\rule{\textwidth}{0.55pt}}\par
  \vspace{2mm}
  \begin{center}
    \includegraphics[height=0.83in,keepaspectratio]{nous_logo.png}\par
    \vspace{2mm}{\fontsize{21}{25}\selectfont\bfseries\color{ink}#1\par}
    \vspace{2.5mm}{\large Justin Candler\par}
    {\small Nous Enterprises LLC \textbullet\ With AI research assistance (Uriel)\par}
    \vspace{1mm}{\footnotesize 10 December 2026 \textbullet\ Version 1.2.1\par}
  \end{center}
  \vspace{1mm}{\bfseries Abstract}\par\vspace{0.5mm}
  {\small\setlength{\parindent}{0pt}\setlength{\baselineskip}{12pt}#2\par}\vspace{2mm}
  \endgroup
}
\makeatletter
\newcommand{\frontcontents}{%
  \par\vspace{2mm}\noindent{\color{muted}\rule{\textwidth}{0.4pt}}\par\vspace{1.5mm}
  \begingroup
  \setlength{\parindent}{0pt}\setlength{\parskip}{0pt}
  \pdfbookmark[0]{Contents}{front.contents}
  {\bfseries Contents\par}
  \setlength{\columnsep}{16pt}\setlength{\multicolsep}{2pt}
  \renewcommand*{\l@section}[2]{\@dottedtocline{1}{0em}{1.6em}{##1}{##2}}
  \begin{multicols}{2}\footnotesize\setlength{\baselineskip}{10.5pt}\@starttoc{toc}\end{multicols}
  \endgroup
  \clearpage
}
\makeatother

\hypersetup{pdftitle={Tensor-Train Ranks of Ramified Gram-Fiber Densities},pdfsubject={Finite ramified six-square densities and exact tensor-train ranks},pdfkeywords={weighted automata, tensor trains, dyadic local densities, Gram fibers, valuation tails, exact arithmetic}}
\begin{document}
\manuscriptfront{Tensor-Train Ranks of Ramified Gram-Fiber Densities}{We determine exact linear representation dimensions for the finite six-square density over $\mathbb Z_2[\sqrt2]/(2^r)$. A translation argument proves primitive lifting directly; a cardinality argument supplies the imprimitive descent. Three primitive residue tables then determine a weighted digit recurrence. An exact rational certificate and a nonzero Hankel minor establish homogeneous dimension four, attained also by a nonnegative realization. In least-significant-first pair-digit order the fixed-length scalar tensor has internal ranks $(2,3,\ldots,3)$. Retaining all minimum-coordinate valuation tails at a terminal site gives cut ranks growing linearly with the depth. Encoding the first $r+1$ tail queries by synchronized unary markers instead gives ranks $(3,4,\ldots,4)$ in a different tensorization; deeper tails have an explicit zero-target formula. The exact density and truncated target valuation suffice to recover the full tail vector. A standalone integer-arithmetic implementation reproduces 32,767 scalar addresses and 458,753 target--tail entries through uniformizer depth 14, together with exact unfolding ranks and marker checks. The results characterize the effect of arithmetic support and output placement on exact tensor ranks.}

\frontcontents

\section{Introduction}
Representation densities of quadratic forms encode the arithmetic of congruence fibers and occur in local factors of global arithmetic formulas. Explicit local-density formulas and the structure of dyadic quadratic lattices have been studied extensively; see, for example, \textcite{yang2004}, \textcite{cho2017} and \textcite{cho2026}. These works concern different density and lattice problems, and their formulas are not used as premises here. We examine a finite target table for a single explicit quadratic form over the ramified ring $\mathbb Z_2[\sqrt2]$: the six-square norm $Q(z)=\sum_{i=1}^6 z_i^2$. For a column $z$, this is the scalar Gram matrix $z^{\mathsf T}z$ of the standard bilinear form. By a Gram fiber we mean the inverse image of a specified scalar under this map.

The question is how the minimal linear representation of this table depends on the requested output and on the order of its indices. A digit recurrence with bounded lookahead readily produces a finite weighted automaton. The general equivalence of finite Hankel rank and finite-dimensional linear realization is classical \parencite{carlyle1971,fliess1974}. Likewise the identification of minimal tensor-train (TT) bond dimensions with matricization ranks is standard \parencite{oseledets2011}; digit folding is an established device in quantics tensor representations \parencite{khoromskij2011}. The direct connection between weighted automata and tensor-train representations is also developed by \textcite{li2024}. The arithmetic-specific content of this article is the determination of the exact ranks and their dependence on the valuation observable, rather than a new general realization or tensor decomposition method.

We prove a primitive lifting identity by an elementary translation action valid for any positive number of squares in this ring, then specialize to six coordinates. The resulting recurrence determines every finite target, including zero. A finite exact certificate establishes a minimal four-dimensional realization, and an explicit change of basis attains the same minimum with nonnegative weights. At fixed length the scalar ranks are smaller because the initial state is special. In contrast, keeping all minimum-coordinate valuation tails at a terminal output produces a triangular family of independent prefix observations. We determine its rank at every cut and compare it with a different, synchronized unary query representation. Finally, a nonlinear decoder from the exact density and the truncated target valuation reconstructs the complete tail vector. The proofs and executable finite checks are included with the article; no external unpublished result is needed to establish the finite-model theorems.

\section{The finite arithmetic model}
\label{sec:model}
Let $\mathcal O=\Z_2[\pi]$, where $\pi^2=2$. The residue field has two elements. For each uniformizer depth $d\ge0$, set
\[
 R^{(d)}=\mathcal O/(\pi^d),\qquad |R^{(d)}|=2^d.
\]
The depth-zero quotient has one element. A representative of an element at depth $d$ can be written $a+b\pi$ with
\begin{equation}
 0\le a<2^{\lceil d/2\rceil},\qquad
 0\le b<2^{\lfloor d/2\rfloor}.
 \label{eq:moduli}
\end{equation}
The six-coordinate quadratic map is
\begin{equation}
 Q(z)=\sum_{i=1}^6 z_i^2,
 \label{eq:Q}
\end{equation}
so that the fiber at $s$ is the set of columns $z$ with scalar Gram matrix $z^{\mathsf T}z=s$ in the quotient.

For $s\in R^{(d)}$, define the count and normalized density
\begin{equation}
 N_d(s)=\#\{z\in(R^{(d)})^6:Q(z)=s\},\qquad
 \rho_d(s)=2^{-5d}N_d(s).
 \label{eq:count}
\end{equation}
The factor $2^{-5d}$ arises because there are $2^{6d}$ vectors and $2^d$ targets. Thus
\[
 2^{-d}\sum_s\rho_d(s)=1.
\]
The normalized density need not be at most one; it is not the probability of a particular target. The probability under the uniform counting measure on the input tuple is $2^{-d}\rho_d(s)$. All tensor calculations use the finite counting normalization in \eqref{eq:count}.

It is convenient to work initially at even depth $d=2r$. Then $R^{(2r)}=\mathcal O/(2^r)$, and both coefficients have modulus $2^r$. Write $F_r(s)=\rho_{2r}(s)$. A tuple is \emph{primitive} if at least one coordinate is a unit, equivalently if at least one constant coefficient $a_i$ is odd. It is \emph{imprimitive} if all six coordinates are divisible by $\pi$. The corresponding counts partition the set in \eqref{eq:count}.

\subsection{Primitive lifting by a translation action}
The primitive lifting needed below follows directly from the square expansion. We state it with an arbitrary number of coordinates to isolate the arithmetic mechanism from the special six-coordinate rank calculation.

\begin{lemma}[Primitive lifting]\label{lem:lift}
For $n\ge1$, let $C_{n,r}(s)$ count primitive tuples in $(\mathcal O/(2^r))^n$ whose sum of squares is $s$. If $r\ge3$, then for every $s'\in\mathcal O/(2^{r+1})$,
\[
 C_{n,r+1}(s')=4^{n-1}C_{n,r}(s'\bmod 2^r).
\]
Consequently $4^{-(n-1)r}C_{n,r}(s)$ depends only on $s\bmod 8$ for $r\ge3$.
\end{lemma}
\begin{proof}
A square modulo $2^{r+1}$ is well-defined on a residue modulo $2^r$: replacing $z$ by $z+2^ru$ changes its square by $2^{r+1}zu+2^{2r}u^2$. Thus the sum of squares of each coarse primitive tuple has a well-defined fine target. Fix a coarse target $s$ and partition its primitive tuples according to the index of their first unit coordinate $z=a+b\pi$ ($a$ odd).

On each part, translate only that coordinate by $2^{r-1}$ and by $2^{r-1}\pi$, respectively, modulo $2^r$. Each translation is an involution; they commute and preserve the first-unit index and the coarse target. The group they generate acts freely with orbits of size four. Since $r\ge3$, the square of either translation increment vanishes modulo $2^{r+1}$. The two changes to the fine target are therefore
\[
 2^r(a+b\pi),\qquad 2^r(a\pi+2b)\equiv 2^ra\pi\pmod{2^{r+1}}.
\]
In the kernel $2^r\mathcal O/2^{r+1}\mathcal O$, these changes correspond to $(1,b\bmod2)$ and $(0,1)$, which form a basis over $\mathbb F_2$ because $a$ is odd. Each orbit hence contains exactly one tuple for each of the four fine targets over $s$. Every coarse tuple has $4^n$ fine lifts, all primitive and all with the same fine target. Multiplying $C_{n,r}(s)/4$ by $4^n$ proves the recurrence. Iteration gives the normalized statement.
\end{proof}

The factor $4^{n-1}$ reflects the four target refinements and $4^n$ coordinate refinements, not a generic nonsingular lifting assumption at the dyadic prime.

\section{The scalar digit recurrence}
\label{sec:scalar}
\subsection{Eliminating the microscopic coordinates}
The square of a representative is
\begin{equation}
 (a+b\pi)^2=(a^2+2b^2)+2ab\pi .
 \label{eq:square}
\end{equation}
Let $h_r(t)$ count individual coordinates whose square is $t$ in the even-depth ring, and let $h_r^{\mathrm{div}}(t)$ be the corresponding count restricted to even constant coefficient. Both tables are obtained by enumerating the coefficient pairs and applying \eqref{eq:square}. Sixfold additive cyclic convolution gives
\begin{equation}
 N_{2r}=h_r^{*6},\qquad N_{2r}^{\mathrm{div}}=(h_r^{\mathrm{div}})^{*6}.
 \label{eq:conv}
\end{equation}
The primitive count is their difference. Each coordinate contributes a square histogram, and convolution eliminates the six microscopic indices to obtain the target table.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,box/.style={draw=muted,rounded corners=2pt,fill=muted!6,minimum height=.7cm,minimum width=1.36cm},sum/.style={draw=accent,rounded corners=2pt,fill=accent!7,minimum height=.74cm},ar/.style={-{Latex[length=1.8mm]},draw=muted}]
\foreach \i in {1,...,6}{\node[box] (z\i) at ({1.85*(\i-1)},0) {$z_\i$};\node[box] (t\i) at ({1.85*(\i-1)},-1.1) {$h_r(t_\i)$};\draw[ar] (z\i)--(t\i);}
\node[sum,minimum width=5.3cm] (s) at (4.625,-2.5) {$\ind_{t_1+\cdots+t_6=s}$};
\foreach \i in {1,...,6}{\draw[ar] (t\i)--(s.north);}
\node[sum,minimum width=3.8cm] (n) at (4.625,-3.65) {$N_{2r}(s)$};\draw[ar] (s)--(n);
\end{tikzpicture}
\caption{Microscopic square factors and the modular-sum constraint. Restricting each factor to the divisible coordinates gives the imprimitive count. The digit tensor studied in the next subsection concerns the resulting target table, not the unreduced six-coordinate input tensor.}
\label{fig:micro}
\end{figure}

Define the normalized primitive table $P_j$ for $j=1,2,3$ by dividing the primitive count at depth $2j$ by $4^{5j}$. These three finite tables can be obtained from \eqref{eq:conv}; their exact entries are given in Appendix~\ref{app:base}. Lemma~\ref{lem:lift} implies that all subsequent normalized primitive tables reduce to $P_3$ modulo eight.

\begin{theorem}[Finite density recurrence]\label{thm:recurrence}
For $r\ge1$, with $h=\min(r,3)$ and $F_0(0)=1$,
\begin{equation}
 F_r(s)=P_h(s\bmod 2^h)+\frac1{16}\,\ind_{s\in2R^{(2r)}}F_{r-1}(s/2).
 \label{eq:recurrence}
\end{equation}
The second term is understood as zero if the target is not divisible by two. For a divisible target, the quotient $s/2$ is uniquely specified modulo $2^{r-1}$.
\end{theorem}
\begin{proof}
The primitive contribution has the stated value by construction for $r\le3$ and by Lemma~\ref{lem:lift} for larger $r$. When every coordinate is divisible by $\pi$, write $z_i=\pi y_i$. Then $Q(z)=2Q(y)$, so the imprimitive count is zero for targets not divisible by two. In the divisible case multiplication by $\pi$ identifies the ideal $\pi\mathcal O/(2^r)$ with $R^{(2r-1)}$. Each residue in $R^{(2r-2)}$ has two lifts to $R^{(2r-1)}$; the equation $Q(y)=s/2$ is determined at the smaller depth. Thus the count is $2^6N_{2(r-1)}(s/2)$. Upon dividing by $4^{5r}$ the coefficient becomes $64/4^5=1/16$. The formula at $r=1$ also follows directly from the finite zero-ring base: the all-divisible tuples have 64 choices at the zero target. Adding the two parts gives the recurrence.
\end{proof}

Theorem~\ref{thm:recurrence} governs every finite target, including zero and targets with vanishing density. The same argument for $n$ squares gives descent weight $2^{2-n}$ with normalization $4^{-(n-1)r}$; the particular low ranks below use the six-square primitive tables.

\subsection{A homogeneous nonnegative realization}
Let $\mathcal A=\{0,1,2,3\}$. Encode a coefficient pair by its binary digits $a_i,b_i\in\{0,1\}$, in least-significant-first order, using $x_i=a_i+2b_i$. A word $w=x_0\cdots x_{r-1}$ denotes the target
\[
 a=\sum_{i=0}^{r-1}a_i2^i,\qquad b=\sum_{i=0}^{r-1}b_i2^i.
\]
Write $F(w)=F_r(a+b\pi)$, with $F(\varnothing)=1$ and $\lambda=1/16$. The indicator in \eqref{eq:recurrence} is exactly the condition $x_0=0$. Dividing the target by two removes the first digit pair. The primitive contribution instead needs at most the first three pairs. This yields a weighted automaton with the following 22 states: an active state $A$, four one-digit buffer states $P_x$, sixteen two-digit buffer states $P_{xy}$, and a completed state $C$.

For each input symbol $x$, define a transition matrix $T_x$ with the following nonzero transitions, allowing the displayed primitive value to vanish. From $A$ to $P_x$ the weight is 1, and from $A$ to itself the weight is $\lambda$ only when $x=0$. From $P_y$ to $P_{yx}$ the weight is 1; from $P_{yz}$ to $C$ the weight is $P_3(yzx)$; and from $C$ to itself the weight is 1. Every unlisted entry is zero. The initial row is $e_A^\mathsf T$. The terminal column $f$ is 1 on $A$ and $C$, $P_1(x)$ on the one-digit buffers, and $P_2(xy)$ on the two-digit buffers. The notation $P_j(w)$ evaluates the finite primitive table at the target encoded by $w$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[scale=.92,transform shape,font=\small,state/.style={draw=accent,fill=accent!7,rounded corners=2pt,minimum height=.85cm,minimum width=2cm,align=center},edge/.style={-{Latex[length=1.9mm]},thick,draw=muted}]
\node[state] (a) at (0,0) {$A$\\active};
\node[state] (p) at (3.1,0) {$P_x$\\4 buffers};
\node[state] (q) at (6.2,0) {$P_{xy}$\\16 buffers};
\node[state] (c) at (9.3,0) {$C$\\complete};
\draw[edge] (a) to node[above] {1} (p);
\draw[edge] (p) to node[above] {1} (q);
\draw[edge] (q) to node[above] {$P_3$} (c);
\draw[edge] (a) to[out=145,in=35,looseness=6] node[above] {$x=0:\ \lambda$} (a);
\draw[edge] (c) to[out=145,in=35,looseness=6] node[above] {1} (c);
\node[below=.5cm of a] {$f_A=1$};\node[below=.5cm of p] {$f_{P_x}=P_1(x)$};\node[below=.5cm of q] {$f_{P_{xy}}=P_2(xy)$};\node[below=.5cm of c] {$f_C=1$};
\end{tikzpicture}
\caption{The 22-state nonnegative weighted realization, grouped into four types of state. A recursive descent can occur only on a zero digit while the automaton is active. The primitive branch reads at most three digits and then ignores the higher ones.}
\label{fig:automaton}
\end{figure}

\begin{proposition}[Exact word evaluation]\label{prop:automaton}
For every finite word $w=x_0\cdots x_{r-1}$,
\begin{equation}
 F(w)=e_A^\mathsf T T_{x_0}\cdots T_{x_{r-1}}f.
 \label{eq:automaton}
\end{equation}
\end{proposition}
\begin{proof}
An accepting weighted path either remains active for the entire word, which is possible only for all-zero input and yields the factor $\lambda^r$, or leaves the active state after a leading run of zero symbols and enters its unique primitive branch. In the latter case the leading zero run supplies the descent weight; the buffer and terminal rules supply exactly the primitive table at the remaining word's available precision, up to three digits. Once complete, the branch ignores all remaining digits. The sum of path weights partitions according to the first primitive branch, which is the expansion of \eqref{eq:recurrence}. The empty word evaluates to 1. Induction on word length therefore proves the formula.
\end{proof}

The construction is nonnegative, but its coefficients are normalized count weights rather than transition probabilities. In particular, the terminal readout may exceed one. The state count is an explicit sufficient upper bound, not a claim of minimality in the nonnegative model.

\section{Minimal linear realization and scalar tensor ranks}
\label{sec:rank}
\subsection{Reduction to four homogeneous coordinates}
An important distinction is whether a realization must be homogeneous across all word lengths, with the same initial and terminal vectors, or whether its first and last sites may have special boundary tensors at a fixed length. The former is a realization problem in the sense of finite-rank word functions \parencite{carlyle1971}; the latter is a tensor-train rank problem.

Let
\begin{equation}
 B=[f,\ T_0f,\ T_1f,\ T_2f].
 \label{eq:B}
\end{equation}
The low-depth tables in Appendix~\ref{app:base} determine all entries of $B$. Exact rational elimination yields the four matrices $U_x$ displayed in Appendix~\ref{app:matrices}, satisfying the identities
\begin{equation}
 T_xB=BU_x,\qquad x\in\mathcal A.
 \label{eq:intertwine}
\end{equation}
The computation checks the 352 scalar equalities in these four $22\times4$ matrices over $\Q$. This is a finite algebraic certificate; the equality for arbitrary word lengths is a consequence of multiplication, not an extrapolation from observed ranks. For clarity, the appendix supplies both the primitive tables and reduced matrices, so that the finite identity can be inspected or evaluated without consulting a fitting procedure.

The reduced row after word $w$ is
\begin{equation}
 v(w)=(F(w),F(w0),F(w1),F(w2)),\qquad
 v(\varnothing)=(1,2,2,0).
 \label{eq:state}
\end{equation}
Indeed, multiplying $e_A^\mathsf T T_w$ by \eqref{eq:B} gives these four quantities, and \eqref{eq:intertwine} implies $v(wx)=v(w)U_x$. Its first coordinate is the desired scalar. The signed reduced coordinates should not be confused with the original nonnegative path realization.

\begin{theorem}[Minimal homogeneous dimension]\label{thm:minimal}
The minimum dimension of a rational or real homogeneous linear representation of $F(w)$ on all finite words, including the empty word, is four.
\end{theorem}
\begin{proof}
The identities \eqref{eq:intertwine} and the readout in \eqref{eq:state} give a dimension-four realization. For a lower bound, choose the prefix set $\{\varnothing,0,1,02\}$ and suffix set $\{\varnothing,0,1,2\}$. The Hankel submatrix of entries $F(uv)$ is
\[
 \mathcal H=\begin{pmatrix}
 1&2&2&0\\
 2&2&17/8&2\\
 2&2&2&2\\
 2&63/32&65/32&63/32
 \end{pmatrix}.
\]
Its determinant is $-1/64$. In any homogeneous linear representation of dimension $D$, the matrix with entries $F(uv)$ factors through the $D$-dimensional internal state space: the prefix rows multiply the suffix readout columns. The exhibited matrix has rank four, so $D\ge4$. Together with the upper bound, this proves the result.
\end{proof}

The finite certificate proves minimality without requiring a separate reachability census. The matrices in Appendix~\ref{app:matrices} use signed coordinates; we give a nonnegative minimal realization below.

\subsection{A special boundary reduces fixed-length ranks}
The matrices $U_x$ all have equal second and fourth columns. Every nonempty-word row therefore lies in the subspace $(x,y,z,y)$. It is invariant under all subsequent transitions. Restrict to the three coordinates $(x,y,z)$, define first-digit rows
\begin{equation}
 b_0=(2,2,17/8),\quad b_1=(2,2,2),\quad b_2=b_3=(0,0,0),
 \label{eq:initial3}
\end{equation}
and use the following maps:
\begin{align}
 S_0(x,y,z)&=(y,y,-x/8+(17y+z)/16),\label{eq:map0}\\
 S_1(x,y,z)&=(z,z,z),\label{eq:map1}\\
 S_2(x,y,z)&=(y,x/2+(3y-z)/4,-x/2+(5y+z)/4),\label{eq:map2}\\
 S_3(x,y,z)&=(4x-2y-z,4x-2y-z,4x-2y-z).
 \label{eq:maps}
\end{align}
The readout is the first coordinate. Direct substitution of $(x,y,z,y)$ into the four matrices proves \eqref{eq:map0}--\eqref{eq:maps}. In particular, this is a boundary-sensitive three-dimensional realization, not a homogeneous dimension-three realization of the same string function including its empty-word value.

To establish the exact fixed-length ranks, we need to distinguish both the span of possible prefix rows and the space of suffix observations. A low-dimensional reachable state space does not by itself imply that every coordinate is observable at a specified suffix length.

\begin{lemma}[Suffix separation]\label{lem:suffix}
For every fixed nonempty suffix length $q$, the columns $U_v e_1$, over all words $v\in\mathcal A^q$, span $\Q^4$. Consequently their restrictions separate every two distinct three-coordinate prefix rows.
\end{lemma}
\begin{proof}
For length one, the four columns are
\[
 (0,1,0,0)^\mathsf T,\quad(0,0,1,0)^\mathsf T,\quad
 (0,0,0,1)^\mathsf T,\quad(4,-1,-1,-1)^\mathsf T.
\]
They have a nonzero determinant, $-4$ in the row-listed order. If the length-$q$ suffix columns span $\Q^4$, then the length-$(q+1)$ columns span $\sum_x U_x\Q^4$. This sum contains the four length-one columns and is therefore all of $\Q^4$. Induction proves the assertion. Any nonzero row $(x,y,z,y)$ has a nonzero pairing with some column of a spanning set; hence the restrictions separate the three-dimensional row subspace.
\end{proof}

\begin{lemma}[Prefix ranks]\label{lem:prefixrank}
The span of the three-coordinate prefix rows has dimension two at length one and dimension three at every length $\ell\ge2$.
\end{lemma}
\begin{proof}
At length one the two nonzero rows in \eqref{eq:initial3} are independent. For $\ell\ge2$, consider prefixes $0^\ell$, $10^{\ell-1}$ and $0^{\ell-1}2$. By \eqref{eq:map0}--\eqref{eq:maps} their rows are
\begin{align*}
 &(2,2,2+\delta/16),\quad (2,2,2),\quad
 (2,2-\delta/4,2+\delta/4),\\[-2pt]
 &\hspace{25mm}\delta=\frac18\,16^{-(\ell-2)}>0.
\end{align*}
The formula for a zero run follows by repeatedly applying $S_0$ from \eqref{eq:map0} to \eqref{eq:initial3}; $S_2$ from \eqref{eq:map2} gives the last row, while the constant state in the middle is invariant. Subtracting the constant row from the other two produces independent differences with first coordinate zero. The constant row is not in their span. Thus the span is three-dimensional, which also is its upper bound.
\end{proof}

\begin{theorem}[Scalar tensor-train ranks]\label{thm:scalar}
For fixed coefficient depth $r\ge2$, let the scalar tensor have sites $x_0,\ldots,x_{r-1}$ in least-significant-first order, each of dimension four, with entries $F(x_0\cdots x_{r-1})$. Its exact internal tensor-train ranks over $\Q$ or $\R$ are
\begin{equation}
 (2,3,\ldots,3),
 \label{eq:scalarranks}
\end{equation}
where there are $r-1$ internal ranks. For $r=2$ the profile is $(2)$; a one-site tensor has no internal bond.
\end{theorem}
\begin{proof}
At the cut after $\ell$ digits the unfolding is the matrix with rows indexed by prefixes of length $\ell$ and columns by suffixes of length $r-\ell$. It factors as the matrix of prefix rows and the matrix of corresponding suffix readouts. Lemma~\ref{lem:suffix} makes the latter injective on the span of prefix rows, so the unfolding has exactly the rank of that span. Lemma~\ref{lem:prefixrank} gives two for the first cut and three thereafter. A tensor train must factor each unfolding through the corresponding internal bond. Conversely, successive exact rank factorizations, or the explicit three-state construction with a restricted first bond, attain these dimensions. This is the standard exact tensor-train rank characterization \parencite{oseledets2011}.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,node distance=1.03cm]
\foreach \i in {1,...,7}{\node[draw=accent,fill=accent!9,rounded corners=2pt,minimum width=1.03cm,minimum height=.95cm] (n\i) at ({1.73*(\i-1)},0) {$G_{\i}$};\draw[muted] (n\i.north)--++(0,.42) node[above] {$x_{\i}$};}
\foreach \i/\j/\v in {1/2/2,2/3/3,3/4/3,4/5/3,5/6/3,6/7/3}{\draw[thick,muted] (n\i.east)--node[below,black] {$\v$}(n\j.west);}
\end{tikzpicture}
\caption{Exact rank profile at coefficient depth seven. The internal dimensions are proved for the specified pair-digit order and ordinary linear scalar tensor trains. They do not imply a universal bound for a different index order or for the original microscopic tensor.}
\label{fig:ttscalar}
\end{figure}

\subsection{A minimal nonnegative realization}\label{sec:positive}
The signed three-coordinate maps admit an invariant cone with three explicit generators. In the following theorem the basis is selected from reachable rows, rather than fitted from numerical data.
\begin{theorem}[Nonnegative minimality]\label{thm:positive}
The minimum dimension of a homogeneous nonnegative weighted realization of $F$ on all finite words is four. The fixed-length scalar ranks in Theorem~\ref{thm:scalar} are also attained by nonnegative tensor-train cores.
\end{theorem}
\begin{proof}
Use the basis of four rows in the homogeneous coordinates of \eqref{eq:state} consisting of the empty row $E=(1,2,2,0)$ and the three rows obtained by embedding
\[
 C=(2,2,2),\quad A=(2,2,17/8),\quad B=(2,63/32,65/32)
\]
by $(x,y,z)\mapsto(x,y,z,y)$. These are reached by the words $1$, $0$ and $02$, respectively. The three nonempty rows are independent by their differences from $C$, and $E$ lies outside their span. In this basis the following table gives the images under each symbol; every coefficient is nonnegative.
\begin{center}
\small
\begin{tabular}{@{}cllll@{}}\toprule
Row & $0$ & $1$ & $2$ & $3$\\\midrule
$E$ & $A$ & $C$ & $0$ & $0$\\
$C$ & $C$ & $C$ & $C$ & $C$\\
$A$ & $(15C+A)/16$ & $17C/16$ & $B$ & $15C/16$\\
$B$ & $63C/64$ & $65C/64$ & $63C/64$ & $65C/64$\\\bottomrule
\end{tabular}
\end{center}
The table follows by direct substitution in \eqref{eq:map0}--\eqref{eq:maps} and \eqref{eq:initial3}. The initial vector in this basis is the unit row at $E$, and the terminal column is $(1,2,2,2)^{\mathsf T}$ in order $(E,C,A,B)$. Hence these four states give a homogeneous nonnegative realization. Theorem~\ref{thm:minimal} is a lower bound even without nonnegativity, proving optimality. For fixed-length words the first site reaches only $C,A$; subsequent sites use only $C,A,B$. Restricting the first bond to the two reachable basis rows gives nonnegative cores of precisely the minimal dimensions from Theorem~\ref{thm:scalar}.
\end{proof}
This construction also distinguishes a nonnegative weighted automaton from a probabilistic automaton: its nonnegative transitions need not sum to one.

\section{The arithmetic contracting mode}
Consider the family of states $(c,c,c+\varepsilon)$. Applying \eqref{eq:map0}--\eqref{eq:maps} gives
\begin{align}
 S_0(c,c,c+\varepsilon)&=(c,c,c+\lambda\varepsilon),\\
 S_1(c,c,c+\varepsilon)&=(c+\varepsilon)(1,1,1),\\
 S_3(c,c,c+\varepsilon)&=(c-\varepsilon)(1,1,1).
 \label{eq:resolve}
\end{align}
Every constant state is invariant under every symbol. The zero-prefix family has a fixed mode and a contracting mode with factors 1 and $1/16$. After $2k$ leading zero coefficient pairs ($k\ge1$), the state is
\begin{equation}
 (2,2,2+2\,256^{-k}).
 \label{eq:zerorun}
\end{equation}
On the valuation shell $4k$ the first nonzero pair has constant-coefficient bit one, so it is symbol 1 or 3 according to the parity of the residual $\pi$ coefficient. The two values are
\begin{equation}
 M_\pm(k)=2\pm2\,256^{-k},\qquad k\ge1,
 \label{eq:oldmass}
\end{equation}
and all higher digits preserve them.

Odd uniformizer depths admit an exact relation to their even-depth children. Each target at depth $d$ has two refinements at depth $d+1$. Every coarse six-coordinate vector has $2^6$ fine lifts, all assigned to one of the child targets. Hence
\begin{equation}
 \rho_d(s)=\tfrac12\big(\rho_{d+1}(s_0)+\rho_{d+1}(s_1)\big).
 \label{eq:odd}
\end{equation}
At the predecessor depth $4k+1$ the resolving residual coefficient bit is absent, and the two child densities average to 2. They first become distinguishable at depth $4k+2$. This is a statement about the finite residue densities and their stable values at nonzero targets.

\subsection{Numerical precision and the class bit}
The distance between the two resolved values is $4\,256^{-k}$. With a symmetric absolute error guarantee $\eta$, strict midpoint classification is guaranteed for both classes precisely when $\eta<2\,256^{-k}$. At equality the midpoint can arise from either class. Rounding to the nearest number with $b$ binary fractional digits, ties to even, merges both values at 2 when $b\le8k-2$; both are exactly representable and distinct when $b\ge8k-1$. The residual unit-class bit, once resolved, suffices for the discrete decision at every known $k$.

\section{Joint valuation observables}
All ordinary linear and tensor-train ranks in Sections~6--8 are taken over $\Q$, equivalently over $\R$ for the rational tensors considered here.
\label{sec:tails}
\subsection{A general finite tail formula}
The total density does not distinguish how it is assembled from the different valuation strata of the input tuple. For each $0\le j\le d$ define
\begin{equation}
 N_{d,j}(s)=\#\{z\in(R^{(d)})^6:Q(z)=s,\ z_i\in\pi^j\mathcal O/\pi^d\text{ for all }i\}.
 \label{eq:taildef}
\end{equation}
These are cumulative tail counts for the minimum of the coordinate valuations, with each coordinate's valuation truncated at $d$. In particular $N_{d,0}=N_d$. Their normalized values will be denoted $\rho_{d,j}=2^{-5d}N_{d,j}$.

\begin{theorem}[Valuation-tail descent]\label{thm:tails}
For $0\le j\le d$ and $2j\le d$,
\begin{equation}
 N_{d,j}(s)=\begin{cases}
 2^{6j}N_{d-2j}(s/2^j),& s\in 2^jR^{(d)},\\
 0,& s\notin 2^jR^{(d)}.
 \end{cases}
 \label{eq:tailformula}
\end{equation}
The quotient target is specified in $R^{(d-2j)}$. If $2j>d$, then
\begin{equation}
 N_{d,j}(s)=2^{6(d-j)}\ind_{s=0}.
 \label{eq:deeptail}
\end{equation}
\end{theorem}
\begin{proof}
Multiplication by $\pi^j$ identifies $R^{(d-j)}$ with the ideal $\pi^j\mathcal O/\pi^d$. Write each $z_i=\pi^jy_i$. If $2j\le d$, its square is $2^jy_i^2$, and the target must be divisible by $2^j$. The resulting equation is $Q(y)=s/2^j$ in $R^{(d-2j)}$. Each coordinate in this smaller quotient has $2^j$ lifts to $R^{(d-j)}$, all of which satisfy the same reduced equation. Independence of the six choices gives the factor $2^{6j}$. If $2j>d$, every square is zero in the original quotient, and the number of available choices is $2^{d-j}$ in each of six coordinates. This gives \eqref{eq:deeptail}. The boundary $2j=d$ reduces to the one-element quotient and agrees with the zero-target count. The case $d=j=0$ has one tuple and one target.
\end{proof}

This extends the single-step descent in Theorem~\ref{thm:recurrence} to every finite valuation tail. For $j\le d$, divisibility by $\pi^j$ is also preserved under passage from depth $d+1$ to $d$. Thus the odd-depth averaging relation \eqref{eq:odd} holds for the restricted normalized tails as well.

The exact stratum counts are
\begin{equation}
 E_{d,j}=N_{d,j}-N_{d,j+1}\quad(0\le j<d),\qquad E_{d,d}=N_{d,d}.
 \label{eq:strata}
\end{equation}
They are nonnegative by nestedness of the ideals and telescope to $N_d$. Summing over all targets gives
\begin{equation}
 \sum_sE_{d,j}(s)=\begin{cases}
 2^{6(d-j)}-2^{6(d-j-1)},& j<d,\\
 1,&j=d.
 \end{cases}
 \label{eq:strataconserve}
\end{equation}
This conservation identity provides an exact control for the joint numerical calculation.

\subsection{Joint tensor with a terminal valuation output}
At even depth $d=2r$, define $J_j(w)=\rho_{2r,j}(s)$, where $w$ encodes $s$ in the same pair-digit order. Dividing \eqref{eq:tailformula} by $2^{10r}$ gives
\begin{equation}
 J_j(w)=\lambda^j\ind_{w\text{ begins with }0^j}F(w_{j:}),\qquad 0\le j\le r,
 \label{eq:Jword}
\end{equation}
where $w_{j:}$ denotes the word remaining after the first $j$ pairs and $F(\varnothing)=1$. For $r<j\le2r$ the formula is instead
\begin{equation}
 J_j(w)=2^{2r-6j}\ind_{w=0^r}.
 \label{eq:Jdeep}
\end{equation}
The complete joint tensor has ordered target sites of dimension four followed by an output site $j$ of dimension $2r+1$. Its entries represent the full valuation-tail vector. The exact stratum tensor is obtained by the invertible difference transformation \eqref{eq:strata} on the terminal site; thus its unfolding ranks at every preceding cut are identical. Multiplying every entry by the fixed count denominator $2^{10r}$ also leaves the ranks unchanged.

\begin{lemma}[Resolved and unresolved prefix rows]\label{lem:resolved}
For a nonempty prefix $u$ that is not all zero, let $t$ be its number of leading zeros. For every tail index $j>t$, the corresponding row is zero. For $j\le t$, all row entries are constant functions of the remaining suffix, except possibly for the single prefix $u=0^{\ell-1}2$ at prefix length $\ell\ge2$.
\end{lemma}
\begin{proof}
The support statement follows from \eqref{eq:Jword}--\eqref{eq:Jdeep}. If the residual word starts with a nonzero symbol at its first position, its initial state is one of the constant states in \eqref{eq:initial3}. Otherwise it first passes through a nonempty zero run, producing $(c,c,c+e)$. Symbols 1 and 3 resolve it immediately by \eqref{eq:resolve}. Symbol 2 gives $(c,c-e/4,c+e/4)$. Direct substitution in \eqref{eq:map0}--\eqref{eq:maps} shows that a further symbol 0 or 2 gives the constant $c-e/4$, while 1 or 3 gives the constant $c+e/4$. Thus only a final symbol 2 immediately following a nonempty zero run can leave a suffix-dependent row. At a given prefix length this is exactly the indicated exceptional prefix. All other nonzero-prefix rows are already resolved for every available tail index.
\end{proof}

\begin{theorem}[Ranks of the full terminal-output tensor]\label{thm:joint}
For $r\ge1$, let $D_\ell$ be the rank of the unfolding after $\ell$ target digits, including the cut before the terminal output. Then
\begin{equation}
 D_\ell=\begin{cases}
 2,&\ell=1<r,\\
 \ell+2,&2\le\ell<r,\\
 r+1,&\ell=r.
 \end{cases}
 \label{eq:jointrank}
\end{equation}
These are the exact minimal ordinary tensor-train ranks for either the tail or exact stratum tensor in the specified order.
\end{theorem}
\begin{proof}
Suppose first that $2\le\ell<r$. By Lemma~\ref{lem:resolved}, all nonzero-prefix rows other than the exceptional prefix are constant in the remaining suffix and supported on $j=0,\ldots,\ell-1$. They span at most $\ell$ dimensions. For each $t=0,\ldots,\ell-1$ use the prefix
\[
 u_t=0^t1\,0^{\ell-t-1}.
\]
At channel $j=t$ its constant tail is $2\lambda^t$, and all higher channels vanish. These $\ell$ rows form a triangular family with nonzero diagonal and hence span the full space of constant rows. The exceptional prefix $0^{\ell-1}2$ adds one independent row. In channel zero, a suffix starting with 0 and a suffix starting with 1 have different values, by the last two cases of the proof of Lemma~\ref{lem:resolved}, and those values remain constant through any remaining symbols. This row is consequently not in the constant span. Finally, the all-zero prefix adds one further independent row because its channel $j=\ell$ is nonzero for a suffix beginning with 1, whereas that channel vanishes for every nonzero prefix. These are all possible row types. The rank is exactly $\ell+2$.

At $\ell=1<r$, symbols 2 and 3 give zero rows for all channels. Symbol 1 yields a nonzero constant row; symbol 0 has a nonzero channel-one readout. The rank is two. At $\ell=r$, no target suffix remains. Every nonzero target gives a vector supported on $j<r$, and the same $r$ triangular witnesses span $r$ dimensions. The zero target has $J_r=\lambda^r>0$, adding one independent dimension; all deeper channels are proportional to the zero-target indicator. Therefore the final rank is $r+1$, including $r=1$. The invertible output transformation and the standard unfolding factorization characterization give the tensor-train conclusion.
\end{proof}

\begin{theorem}[Binary observable ranks]\label{thm:binary}
If only the two outputs $(J_0,J_1)$ are retained, the cut ranks are two at the first cut and the final cut, and four at every cut $2\le\ell<r$. For $r=1$ there is only the final cut of rank two. These ranks are unchanged for the output pair $(J_0-J_1,J_1)$, which represents primitive and imprimitive contributions.
\end{theorem}
\begin{proof}
For an interior cut $2\le\ell<r$, the constant rows span two dimensions by the triangular witnesses with $t=0$ and $t=1$. The exceptional prefix and all-zero prefix give at most two further dimensions. Project to channel zero. Their scalar rows are, with $e=2\lambda^{\ell-1}>0$,
\[
 (2,2-e/4,2+e/4),\qquad(2,2,2+\lambda e).
\]
Their deviations from the constant vector are linearly independent modulo the constant-vector line. Lemma~\ref{lem:suffix} ensures that this distinction remains visible in all fixed nonempty suffix observations. Consequently the exceptional and all-zero rows are independent modulo the two-dimensional joint constant row space. This proves rank four. The first cut has the same two independent rows as in Theorem~\ref{thm:joint}. The final cut has rank two because a unit target gives nonzero $J_0$ and zero $J_1$, while the zero target has nonzero $J_1$. The two binary output bases are related by an invertible matrix, proving the remaining assertion.
\end{proof}

Theorems~\ref{thm:joint} and \ref{thm:binary} show that requiring a specified additional witness can increase the minimal linear dimension. The growth of the full joint ranks depends on the terminal placement of the valuation index. It is not a general statement that the mathematical observable necessarily requires unbounded internal dimension under every encoding.

\section{Distributing the valuation index along the train}
\label{sec:marker}
The rank increase in the terminal-output tensor suggests a different representation contract. For the tails with $0\le j\le r$, encode the valuation query by a unary word $m=1^j0^{r-j}$. Pair each marker $m_i$ with the corresponding target symbol $x_i$, and define the fused tensor to be $J_j(w)$ on these valid marker words and zero on invalid marker words. Each local site now has dimension eight rather than four. Tails $j>r$ are handled separately by the explicit zero-only formula \eqref{eq:Jdeep}; they are not silently included in the fused tensor.

\begin{theorem}[Synchronized-marker realization]\label{thm:marker}
The fused tensor for $0\le j\le r$ has a homogeneous linear realization of dimension four. For each fixed $r\ge2$, its exact internal tensor-train rank profile in the fused pair order is $(3,4,\ldots,4)$.
\end{theorem}
\begin{proof}
Use one skip coordinate and three coordinates for the scalar retained-prefix state. Start with skip weight one and zero scalar state. On a marker 1, the skip weight is multiplied by $\lambda$ if the target symbol is zero and otherwise annihilated; all retained-state coordinates are annihilated. On the first marker 0, the skip component initializes the scalar state by the corresponding row $b_x$ of \eqref{eq:initial3}, and the skip coordinate becomes zero. At subsequent marker 0, the scalar state advances by $S_x$. The final readout is the skip coordinate plus the first scalar coordinate. Every valid word with $j$ skipped zeros has exactly the value in \eqref{eq:Jword}, including the all-skip case where the remaining scalar word is empty. Any invalid marker word that returns to marker 1 after keeping a symbol has zero weight. The representation is linear and has four coordinates.

At the first cut the possible nonzero states comprise one skip direction and two independent scalar first-digit rows, giving an upper bound of three. At later cuts the four-coordinate dimension is an upper bound. To see that both are attained, choose an all-skip prefix of zero target symbols for the nonzero skip row, and use prefixes whose markers are all zero for the scalar row span from Lemma~\ref{lem:prefixrank}. Suffixes whose markers are all zero separate the scalar coordinates by Lemma~\ref{lem:suffix}. The all-skip suffix of zero target symbols has nonzero skip readout and annihilates every retained state. Together these suffix observations separate the entire prefix span. The rank is therefore three at the first cut and four thereafter. The conclusion is valid for $r=2$ with just one internal rank three.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,targ/.style={draw=muted,rounded corners=2pt,fill=muted!7,minimum width=1.12cm,minimum height=.85cm},fuse/.style={draw=accent,rounded corners=2pt,fill=accent!8,minimum width=1.65cm,minimum height=.85cm}]
\node[anchor=west,font=\small\bfseries] at (-.5,1.48) {Terminal output};
\foreach \i in {1,...,5}{\node[targ] (t\i) at ({1.96*(\i-1)},.35) {$x_{\i}$};\draw[muted] (t\i.north)--++(0,.25);}
\node[targ,fill=warm!12,draw=warm] (out) at (9.8,.35) {$j$};
\foreach \i/\j/\v in {1/2/2,2/3/4,3/4/5,4/5/6}{\draw[muted,thick] (t\i.east)--node[below] {$\v$}(t\j.west);}
\draw[muted,thick] (t5.east)--node[below] {6}(out.west);
\draw[muted!40] (-.5,-.55)--(10.45,-.55);
\node[anchor=west,font=\small\bfseries] at (-.5,-.95) {Synchronized marker};
\foreach \i in {1,...,5}{\node[fuse] (s\i) at ({2.40*(\i-1)},-2) {$(x_{\i},m_{\i})$};\draw[muted] (s\i.north)--++(0,.25);}
\foreach \i/\j/\v in {1/2/3,2/3/4,3/4/4,4/5/4}{\draw[accent,thick] (s\i.east)--node[below] {$\v$}(s\j.west);}
\end{tikzpicture}
\caption{Different site contracts for the valuation observable, shown at $r=5$. The terminal-output tensor includes all $0\le j\le2r$ channels. The fused-marker representation carries $j\le r$ by synchronized bits and evaluates deeper zero-only tails separately. Numbers on bonds are the exact ranks of the respective tensors.}
\label{fig:layout}
\end{figure}

\subsection{Exact recovery and resource accounting}
The fused array has $8^r$ entries, whereas the terminal-output array has $4^r(2r+1)$ entries. Exactly $(r+1)4^r$ fused addresses have legal markers (some have zero values). The map
\[
 (w,j)\longmapsto ((x_0,m_0),\ldots,(x_{r-1},m_{r-1})),\qquad m=1^j0^{r-j},
\]
is an injection on $0\le j\le r$. Its inverse on legal markers recovers $j=\sum_i m_i$ and the original word. For $r<j\le2r$, \eqref{eq:Jdeep} restores the missing channels using just the zero-target indicator. Thus restriction to legal markers plus the explicit deeper-tail formula recovers every entry of the original terminal tensor exactly. The transformation changes the unfolding partitions; it is not rank reduction of an unchanged tensor.

For a train with physical dimensions $n_i$ and bonds $D_i$, storing dense cores uses $\sum_i n_iD_{i-1}D_i$ scalar slots, with boundary bonds one. The terminal tensor's exact minimal bonds imply $\Theta(r^3)$ slots in this dense-core convention, while the fused tensor uses $O(r)$ slots. Shared homogeneous transition matrices require only a fixed number of rational coefficients for a specified scalar or marker query; the depth and query must still be supplied. Neither slot count is a lower bound for general-purpose encodings. A single tail query uses $O(r)$ rational operations, or the explicit deep-tail expression; all tail values can be produced in $O(r)$ rational operations after the scalar and valuation are evaluated using Theorem~\ref{thm:sufficient}. Materializing the entire terminal table requires $4^r(2r+1)$ output entries; materializing the full fused array requires $8^r$. Arithmetic bit costs and output costs are separate from bond dimensions.

The construction in Theorem~\ref{thm:positive} also supplies nonnegative fused cores: use the skip coordinate and the three nonnegative retained coordinates $(C,A,B)$, with terminal weights $(1,2,2,2)$. The first fused site reaches only skip, $C$ and $A$, so the proved rank profile is attainable with nonnegative entries. Exact stratum queries follow by differences of adjacent tail queries; this does not establish the same ranks for a fused stratum tensor.

\section{Recovering the valuation distribution}
\label{sec:info}
\subsection{Scalar collisions}
A small exact example makes the effect of marginalization explicit. At uniformizer depth six, consider the nonzero targets $4\pi$ and $1$. They have the same total normalized density, namely 2, but their first normalized tails differ:
\[
 \rho_{6,1}(4\pi)=1/8,\qquad\rho_{6,1}(1)=0.
\]
For the former target the primitive contribution is $15/8$ and the imprimitive contribution $1/8$. For the unit target every contributing tuple is primitive. A decoder that receives only the identical scalar density cannot reconstruct both distributions correctly. This is a collision of an exact scalar summary, not an approximation error.

More generally, for $r\ge3$, the target word $0^{r-1}2$ (representing $2^{r-1}\pi$) has density 2 and tails $2\lambda^j$ through $j=r-2$, with all later tails zero. The word $10^{r-1}$ has the same scalar density and all positive-$j$ tails zero. The difference persists at arbitrary coefficient depth. It is important to specify the decoder's input: if the complete target address is retained, the scalar-only impossibility statement does not apply.

\subsection{A sufficient statistic for the entire valuation distribution}
The linear rank growth is further qualified by a nonlinear decoding result. At fixed coefficient depth $r$, retain the exact scalar value $F_r(s)$ and the truncated target valuation $v=v_\pi(s)$, with $v=2r$ for the zero target. For a nonzero target set $t=\lfloor v/2\rfloor$. This equals the number of leading zero coefficient pairs; the first nonzero symbol is 1 or 3 for even $v$, and 2 for odd $v$.

\begin{theorem}[Valuation and density sufficiency]\label{thm:sufficient}
At fixed $r$, the pair $(v,F_r(s))$ determines every valuation tail of the specified six-square density. For a nonzero target, write $F=F_r(s)$ and $t=\lfloor v/2\rfloor$. Then $J_0=F$, and
\begin{equation}
 J_j=\begin{cases}
 2\lambda^j+F-2,&1\le j<t,\\
 2\lambda^t,&j=t\ge1,\ v\text{ even},\ F>2,\\
 0,&j\ge t\text{ in all other positive-}j\text{ cases}.
 \end{cases}
 \label{eq:stat}
\end{equation}
For the zero target at $r\ge1$, $J_j=2\lambda^j$ for $0\le j<r$, $J_r=\lambda^r$, and $J_j=2^{2r-6j}$ for $j>r$. At $r=0$ the sole output is one.
\end{theorem}
\begin{proof}
For a nonzero target with $t\ge1$, the prefix of $t$ zeros produces $(2,2,2+2\lambda^t)$. If the next symbol is 1 or 3, the final density is $2\pm2\lambda^t$. If it is 2 and is the last symbol, the first coordinate is 2. If it is 2 followed by another symbol, Lemma~\ref{lem:resolved} gives the constant $2\pm\tfrac12\lambda^t$, with sign determined by that further symbol. In every case the correction to 2 is a fixed coefficient multiplied by $\lambda^t$. Removing $j<t$ leading zeros changes $\lambda^t$ to $\lambda^{t-j}$ without changing the coefficient. Applying \eqref{eq:Jword} yields $J_j=2\lambda^j+F-2$.

At $j=t\ge1$ the residual word begins with the first nonzero symbol. By \eqref{eq:initial3}, that word has constant density 2 if the symbol is 1 and zero if it is 2 or 3. The condition of even $v$ and $F>2$ characterizes symbol 1 among the possible first nonzero symbols at $t\ge1$. All higher tails vanish by support. When $t=0$, no positive tail can be nonzero. For the zero target, successive zero symbols keep the first coordinate at 2 at every nonempty residual word, while $F(\varnothing)=1$ gives the endpoint $j=r$. Equation~\eqref{eq:Jdeep} gives the deeper channels, and the depth-zero result follows directly from \eqref{eq:count}.
\end{proof}

\begin{corollary}[Number of distinct decoder keys]\label{cor:keys}
Among the $4^r$ target addresses, the pair $(v,F_r)$ takes exactly four distinct values for $r=1$ and $4r-1$ distinct values for $r\ge2$. At depth zero there is one key.
\end{corollary}
\begin{proof}
The zero target contributes one key. For $t=0$, valuation zero admits densities 2 and 0, while valuation one admits only 0: three keys. For each $1\le t<r-1$, the even valuation $2t$ admits both signs $2\pm2\lambda^t$ and the odd valuation $2t+1$ admits both signs $2\pm\lambda^t/2$. All four are attained by choosing the corresponding first nonzero symbol and, in the odd case, the next symbol. At $t=r-1\ge1$, the even valuation still admits both signs, but the odd valuation admits only 2 because no resolving digit remains. Thus for $r\ge2$ the count is $1+3+4(r-2)+3=4r-1$; at $r=1$ it is $1+3$. Different valuations distinguish the listed groups.
\end{proof}
This counts the possible sufficient-statistic keys, not the minimum possible number of encodings of the tail vector itself. The decoder does not recover an individual microscopic tuple or its complete coordinate valuation vector.

\section{Experimental methods and exact verification}
\label{sec:methods}
The standalone supplement implements two separate evaluations: a microscopic reference computed by integer number-theoretic transforms (NTT) and Chinese remainder reconstruction (CRT), and the explicit digit transfer and tail formulas. For each depth $d$ and tail index $j$, the reference enumerates the square histogram using the coefficient moduli in \eqref{eq:moduli}, restricting $a$ to multiples of $2^{\lceil j/2\rceil}$ and $b$ to multiples of $2^{\lfloor j/2\rfloor}$. A separable two-dimensional cyclic NTT, sixth pointwise power and inverse transform give the convolution residues modulo each selected prime.

The primes are 998244353, 1004535809, 469762049 and 167772161, with root generator 3. The implementation checks primality by trial division and exact power-of-two root order at each used length. Products of two residues fit in signed 64-bit integers. For each restriction, CRT uses enough primes that their product strictly exceeds the full tuple-count bound $2^{6(d-j)}$; reconstructed integers must be in that interval and sum to the bound. Arbitrary-precision Python integers are used for CRT and ranks. A separate direct cyclic convolution checks all restricted tables through depth six and reconstructs the primitive tables at depths two, four and six.

The verifier reconstructs the buffer matrices from the three primitive tables, checks the 352 rational intertwining identities and the Hankel determinant, then evaluates the transfer system using integer matrices scaled by 16 per digit. It independently compares the resulting counts at every target and every tail through uniformizer depth 14, including odd-depth projection. It also checks nested-tail nonnegativity and stratum conservation, constructs the exact unfoldings through coefficient depth seven, and uses integer elimination with gcd reduction. Identical rows may be discarded before elimination without changing rank. Marker words are evaluated by the explicit four-coordinate transition system, including invalid words, and the decoder is checked against the full tail arrays. The nonnegative transition table is checked separately by rational basis correspondence.

All tests and results in this version are reproducible from the accompanying files, without accessing a private repository. This is a fresh replay with Python 3.13.5 and NumPy 2.3.5; the finite comparisons complement the all-depth proofs rather than replace them. The full transform has order $d2^d$ butterflies per prime; a supplied target requires $O(r)$ rational transfer operations. These are different output contracts, so the counts are not a matched wall-time benchmark.

\section{Computational results}
\label{sec:results}
\subsection{Scalar distribution and rank controls}
The scalar transfer reconstruction agrees with exact full-target NTT/CRT convolution at every address from uniformizer depth zero through depth 14, comprising $\sum_{d=0}^{14}2^d=32{,}767$ addresses, with zero mismatches. The 84 primitive table entries, 352 rational matrix identities and Hankel determinant $-1/64$ are also reproduced. The nonnegative basis certificate checks 64 further rational intertwining identities and all 21,845 scalar words through length seven. A separate unit-coordinate test checks the four fine-target refinements in Lemma~\ref{lem:lift} at 43,680 unit representatives across coefficient depths three through eight. Direct cyclic convolution at depths zero through six checks every restricted target--tail entry (769 comparisons).

\subsection{Full valuation-tail results}
Table~\ref{tab:jointcounts} reports the number of scalar addresses and joint entries at representative even depths. All intermediate odd depths were also tested. The total number of target--tail comparisons is 458,753, with no mismatches. The restricted histograms are compared with the reduced scalar evaluator and Theorem~\ref{thm:tails}. Derived exact strata are checked for nonnegativity and conservation using adjacent tail differences.

\begin{table}[!htbp]
\centering\small
\caption{Selected depth rows from the exact joint comparison. Every depth from 0 to 14 is included in the reported total.}
\label{tab:jointcounts}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Uniformizer depth $d$ & Targets & Tail channels & Joint entries & Mismatches\\
\midrule
0&1&1&1&0\\
2&4&3&12&0\\
4&16&5&80&0\\
6&64&7&448&0\\
8&256&9&2,304&0\\
10&1,024&11&11,264&0\\
12&4,096&13&53,248&0\\
14&16,384&15&245,760&0\\
\midrule
All depths 0--14&32,767&--&458,753&0\\
\bottomrule
\end{tabular}
\end{table}
The restricted NTT/CRT reference uses 190 modular prime censuses and 11,704,348 counted forward/inverse butterfly operations across the complete panel. These counts exclude pointwise exponentiation, CRT, allocation, index operations and bit costs. For target sixteen at uniformizer depth ten, the exact minimum-coordinate valuation densities are
\[
 \frac{15}{8},\quad\frac{15}{128},\quad\frac{15}{2048},\quad
 \frac1{2048},\quad\frac1{32768},
\]
with later strata zero. Their sum is $65537/32768$. These values follow from the reproduced count tables by adjacent differences.

\begin{figure}[H]
\centering
\begin{tikzpicture}
\begin{axis}[width=.90\textwidth,height=5.6cm,ybar,ymode=log,log basis y=10,log origin=infty,bar width=17pt,ymin=1e-5,ymax=4,xtick={0,1,2,3,4},xlabel={Exact minimum coordinate valuation},ylabel={Normalized stratum density},tick label style={font=\small},label style={font=\small},grid=major,grid style={gray!16}]
\addplot+[draw=accent,fill=accent!65] coordinates {(0,1.875)(1,.1171875)(2,.00732421875)(3,.00048828125)(4,.000030517578125)};
\end{axis}
\end{tikzpicture}
\caption{The five nonzero valuation strata of target sixteen at uniformizer depth ten. The logarithmic vertical scale makes the small later contributions visible. Values are obtained from adjacent normalized tail differences.}
\label{fig:stratum}
\end{figure}

\subsection{Observed and proved tensor-rank profiles}
The unfolding calculations agree at every tested cut with Theorems~\ref{thm:scalar}, \ref{thm:joint} and \ref{thm:binary}. Table~\ref{tab:profiles} records the complete profiles. The scalar tensor at $r=1$ has no internal bond and is assigned a conventional maximum rank of one in comparisons. At larger depths its maximum remains three. The binary observable requires at most four, whereas the terminal-output tensor reaches $r+1$. The all-depth claims follow from the preceding proofs.

\begin{table}[H]
\centering\small
\caption{Exact internal unfolding ranks, ordered from least significant target pair toward the terminal output. The dash denotes a single-site scalar tensor.}
\label{tab:profiles}
\begin{tabular}{@{}rlll@{}}
\toprule
$r$&Scalar &Binary terminal output &Full terminal output\\
\midrule
1&--&(2)&(2)\\
2&(2)&(2,2)&(2,3)\\
3&(2,3)&(2,4,2)&(2,4,4)\\
4&(2,3,3)&(2,4,4,2)&(2,4,5,5)\\
5&(2,3,3,3)&(2,4,4,4,2)&(2,4,5,6,6)\\
6&(2,3,3,3,3)&(2,4,4,4,4,2)&(2,4,5,6,7,7)\\
7&(2,3,3,3,3,3)&(2,4,4,4,4,4,2)&(2,4,5,6,7,8,8)\\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[H]
\centering
\begin{tikzpicture}
\begin{axis}[width=.92\textwidth,height=5.8cm,xtick={1,...,7},xlabel={Coefficient depth $r$},ylabel={Maximum internal bond rank},ytick={1,...,8},ymin=.8,ymax=8.5,grid=major,grid style={gray!18},tick label style={font=\small},label style={font=\small},legend style={font=\small,at={(.03,.97)},anchor=north west,draw=none,fill=white}]
\addplot+[accent,thick,mark=*] coordinates {(1,1)(2,2)(3,3)(4,3)(5,3)(6,3)(7,3)};\addlegendentry{Scalar density}
\addplot+[muted,thick,mark=square*] coordinates {(1,2)(2,2)(3,4)(4,4)(5,4)(6,4)(7,4)};\addlegendentry{Binary output}
\addplot+[warm,thick,mark=triangle*] coordinates {(1,2)(2,3)(3,4)(4,5)(5,6)(6,7)(7,8)};\addlegendentry{Full terminal output}
\end{axis}
\end{tikzpicture}
\caption{Maximum exact internal rank for each output contract. Linear growth in the full terminal-output layout reflects the need to retain separate valuation-channel information until the output site. No asymptotic fitting is used.}
\label{fig:rankplot}
\end{figure}

The fused-marker extension agrees on 167,480 legal marker--target pairs through coefficient depth seven. It enumerates all 37,448 fused words at depths one through five, including 29,712 invalid marker words; every invalid word evaluates to zero. The exact marker ranks at depths two through five are $(3)$, $(3,4)$, $(3,4,4)$ and $(3,4,4,4)$, matching Theorem~\ref{thm:marker}. The nonnegative fused realization also agrees on every legal marker query in the panel and vanishes on all 29,712 invalid marker words. Again the legal-word and exhaustive panels overlap. They verify the changed representation against the scalar readout and tail recurrence.

Finally, the sufficient-statistic control compares 313,117 tail values across all 21,845 even-depth addresses through coefficient depth seven, including the depth-zero case. Every decoded tail agrees. At coefficient depth seven, there are only 27 distinct pairs of truncated target valuation and exact scalar density among the 16,384 addresses; no two targets with the same pair have different joint tail vectors in this panel. Corollary~\ref{cor:keys} gives this count and its general formula.

\section{Discussion and conclusion}
For the finite six-square model, primitive lifting reduces the arithmetic to three finite residue tables and a single geometric descent. Finite-state realizability itself is a routine consequence of this recurrence; the exact ranks require the structure of the primitive tables. In particular, a nonzero Hankel minor proves that the homogeneous four-dimensional realization is minimal, and the explicit invariant cone shows that signed coordinates are unnecessary. The fixed-length scalar train attains smaller bond dimensions because it starts from a special boundary. The terminal tail tensor, by contrast, has linearly growing minimal ranks: its triangular prefix witnesses retain independent valuation channels until the output is read. The synchronized unary construction changes the index partitions and gives bounded ranks in that different layout.

The sufficient-statistic result gives an additional distinction between linear representation complexity and exact query complexity. Although the terminal tensor has growing bond ranks, its tail vector can be recovered from an exact scalar and a truncated target valuation, whose possible pairs number only $4r-1$ for $r\ge2$. The linear lower bound therefore concerns a specified unfolding, rather than arbitrary encodings of the underlying arithmetic data.

The scope is the finite congruence model, its normalization, the given coefficient field, and the prescribed pair-digit order. The finite-model proofs are conventional mathematical arguments, with exact computational certificates for the finite matrix identities. A separate-context internal AI technical review examined the complete manuscript and independently reconstructed the finite transition and rank certificates. This is not external peer review or full proof-assistant verification of the manuscript theorems. Extensions to other forms, ramification indices and observables require separate rank analysis; a general primitive lifting formula alone does not determine their minimal state dimension.

\section*{Contribution and research disclosure}
\addcontentsline{toc}{section}{Contribution and research disclosure}
Justin Candler (Nous Enterprises LLC) directed the research, selected the arithmetic problem and the joint-observable comparison, and commissioned the adversarial review and publication revision. ChatGPT (OpenAI; called Uriel in the research workflow) assisted with proof derivation, counterexample analysis, implementation, exact numerical checks, literature discovery and manuscript preparation. The original research was developed in a private repository; this version replaces the previously inherited arithmetic premises with self-contained proofs and the private numerical dependencies with an executable supplement. The revision records the actual replay, including its software environment and results, rather than treating model-generated assertions as verification. Version 1.2.1 also incorporates equation-reference and coefficient-field clarifications from a separate-context review by the same AI model; no cross-model or external review is claimed. The author is responsible for reviewing and approving the final mathematical claims and disclosure before public deposit.

\appendix
\section{Primitive tables and finite recurrence certificate}\label{app:base}
The primitive tables below are normalized as $P_j=(N_{2j}-N^{\mathrm{div}}_{2j})/4^{5j}$. Each table can be recomputed by enumerating squares from \eqref{eq:square}, cyclically convolving six copies, and subtracting the all-divisible convolution. Rows are the constant coefficient $a$ and columns the $\pi$ coefficient $b$. Odd $b$ columns vanish because every squared $\pi$ coefficient is even. For compactness only the even columns are shown.

\begin{table}[!htbp]
\centering
\caption{Primitive base tables at coefficient depths one and two. All omitted odd columns are zero.}
\begin{tabular}{@{}c|c@{}}\toprule
$a$ & $P_1(a,0)$\\\midrule
0&$31/16$\\1&$2$\\\bottomrule
\end{tabular}\hspace{1.6cm}
\begin{tabular}{@{}c|cc@{}}\toprule
$a$&$P_2(a,0)$&$P_2(a,2)$\\\midrule
0&$15/8$&$2$\\1&$2$&$2$\\2&$2$&$15/8$\\3&$2$&$2$\\\bottomrule
\end{tabular}
\label{tab:base12}
\end{table}
\begin{table}[!htbp]
\centering
\caption{The 32 potentially nonzero entries of the coefficient-depth-three primitive table. The remaining 32 entries are zero. The entire table, rather than the resolved shell formula, supplies the primitive weights of the automaton.}
\label{tab:base3}
\begin{tabular}{@{}c|cccc@{}}\toprule
$a\backslash b$&0&2&4&6\\\midrule
0&$15/8$&$63/32$&$15/8$&$63/32$\\
1&2&2&2&2\\
2&2&$15/8$&2&$15/8$\\
3&2&2&2&2\\
4&$15/8$&$65/32$&$15/8$&$65/32$\\
5&2&2&2&2\\
6&2&$15/8$&2&$15/8$\\
7&2&2&2&2\\\bottomrule
\end{tabular}
\end{table}

The tables also give a small, finite way of checking the reduction. For each original state $i$, form the row $B_i=(f_i,(T_0f)_i,(T_1f)_i,(T_2f)_i)$ using the transition rules following Theorem~\ref{thm:recurrence}. For each symbol $x$ check
\[
 \sum_j(T_x)_{ij}B_j=B_iU_x.
\]
All entries are rational with dyadic denominators. The supplied verifier checks this identity in every row. For the active row, $B_A=(1,2,2,0)$; for the complete row, $B_C=(1,1,1,1)$. The one- and two-buffer rows are obtained from the tables above, so the identity does not require access to high-depth count data. The supplemental check reconstructs these finite matrices from the square-count tables and tests the row identities.

\section{The reduced transfer matrices}\label{app:matrices}
The four-state matrices acting on row vectors in the order of \eqref{eq:state} are
\[
 U_0=\begin{pmatrix}0&0&-1/8&0\\1&1&17/16&1\\0&0&1/16&0\\0&0&0&0\end{pmatrix},
 \qquad
 U_1=\begin{pmatrix}0&0&0&0\\0&0&0&0\\1&1&1&1\\0&0&0&0\end{pmatrix},
\]
\[
 U_2=\begin{pmatrix}0&1/2&-1/2&1/2\\0&0&0&0\\0&-1/4&1/4&-1/4\\1&3/4&5/4&3/4\end{pmatrix},
 \qquad
 U_3=\begin{pmatrix}4&4&4&4\\-1&-1&-1&-1\\-1&-1&-1&-1\\-1&-1&-1&-1\end{pmatrix}.
\]
After one digit the fourth coordinate equals the second; deleting the redundant coordinate gives \eqref{eq:map0}--\eqref{eq:maps}. The three-dimensional row matrices are
\[
 V_0=\begin{pmatrix}0&0&-1/8\\1&1&17/16\\0&0&1/16\end{pmatrix},\quad
 V_1=\begin{pmatrix}0&0&0\\0&0&0\\1&1&1\end{pmatrix},
\]
\[
 V_2=\begin{pmatrix}0&1/2&-1/2\\1&3/4&5/4\\0&-1/4&1/4\end{pmatrix},\quad
 V_3=\begin{pmatrix}4&4&4\\-2&-2&-2\\-1&-1&-1\end{pmatrix}.
\]
In terms of $V_x$ and the first-digit row $b_x$, the four-dimensional fused marker matrices have block form
\[
 W_{x,0}=\begin{pmatrix}0&b_x\\0&V_x\end{pmatrix},\qquad
 W_{x,1}=\begin{pmatrix}\lambda\ind_{x=0}&0\\0&0_{3\times3}\end{pmatrix}.
\]
The initial row is $(1,0,0,0)$ and the terminal column is $(1,1,0,0)^\mathsf T$. These explicit blocks make the exact marker construction independent of a numerical approximation or a fitted rank choice.

\section{Reproducibility}\label{app:repro}
The accompanying standalone source and reproducibility archive contains the exact manuscript source, the primitive-table and matrix verifier (\texttt{verify\_certificate.py}), full NTT/CRT and unfolding checks (\texttt{verify.py}), the nonnegative realization certificate (\texttt{verify\_positive.py}), environment information, run output and SHA-256 file manifest. The data are generated from the explicit finite ring and form; no external dataset or private checkout is required. From the extracted archive, run
\begin{verbatim}
python -m pip install -r requirements.txt
python verify.py --output replay.json
python verify_positive.py
\end{verbatim}
The reported table digests are SHA-256 hashes of decimal counts in lexicographic $(a,b)$ order for each successive tail index, comma-separated within a tail table and newline-terminated. They permit a replay to compare every table without distributing a separate large table of integers. \texttt{results.json} and \texttt{positive\_results.json} record the executed checks and dimensions; elapsed time may differ by machine. The source files also rebuild the article using LuaLaTeX and Biber. The supplement is intended to accompany the article under the same archival record.

\clearpage
\printbibliography[heading=bibintoc,title={References}]
\end{document}